\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1.15in]{geometry}
\usepackage{amssymb,mathtools,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=green!50!black,urlcolor=blue,
 bookmarksnumbered=true,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={NP-hardness of T+CNOT circuit optimisation and the binary Tensor Game},
pdfauthor={Mark Obozov, Alexander Chervov, Stas Diener, Anatoly Dymarsky, Igor Kiselev, Ivan Koltsov, Fedor Levkovich-Maslyuk, Ivan Litvak, Andrei Smolensky, Alex Soibelman, Sergei Uskov, Mansur Ziiatdinov},
pdfsubject={A reduction from graph 3-colourability to minimum binary cube length}}
\makeatletter
\def\l@section{\@tocline{1}{0.55pt}{1pc}{}{\fontsize{10.6}{11.6}\selectfont}}
\def\l@subsection{\@tocline{2}{0pt}{3pc}{2.7em}{\fontsize{9.3}{10.2}\selectfont}}
\makeatother
\numberwithin{equation}{section}
\newtheorem{result}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\F}{\mathbb F_2}
\newcommand{\T}{\mathcal T}
\newcommand{\CNOT}{\mathrm{CNOT}}
\newcommand{\tagset}{\mathcal M}
\newcommand{\data}{\mathcal X}
\newcommand{\holes}{\mathcal P}
\newcommand{\RM}{\mathrm{RM}}
\newcommand{\CC}{\mathcal C}
\newcommand{\dotp}[2]{\langle #1,#2\rangle}
\newcommand{\tw}{\mathbin{\wedge}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\game}{\textnormal{\textsc{TensorGame}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{doi:#1}}}
\newcommand{\Lean}[1]{\texttt{#1}}

\allowdisplaybreaks[1]
\title[NP-hardness of $T+$CNOT circuit optimisation]{NP-hardness of $T+$CNOT circuit optimisation\\ and the binary Tensor Game}
\author[M. Obozov et al.]{Mark Obozov \and Alexander Chervov \and Stanislav Diner \and Anatoly Dymarsky \and\\
Igor Kiselev \and Ivan Koltsov \and Fedor Levkovich-Maslyuk \and Ivan Litvak \and\\
Andrei Smolensky \and Alex Soibelman \and Sergei Uskov \and Mansur Ziiatdinov}
\address[M. Obozov]{Innopolis AI Center}
\address[A. Chervov]{Institut Imagine, Paris, France}
\address[S. Diner]{Independent researcher}
\address[A. Dymarsky]{University of Kentucky, Lexington, KY, USA}
\address[I. Kiselev]{Accenture}
\address[I. Koltsov]{Institute of Artificial Intelligence, RTU MIREA, Moscow, Russia}
\address[F. Levkovich-Maslyuk]{Centre for Mathematical Science, City St George's, University of London, London, UK}
\address[I. Litvak]{Independent researcher}
\address[A. Smolensky]{Neapolis University Pafos, Paphos, Cyprus}
\address[A. Soibelman]{Institut des Hautes \'Etudes Scientifiques (IHES), Bures-sur-Yvette, France}
\address[S. Uskov]{Independent researcher}
\address[M. Ziiatdinov]{University of Messina, Messina, Italy}
\begin{document}
\begin{abstract}
We prove that deciding whether a binary signature tensor is a sum
of at most $k$ symmetric cubes is NP-complete. Thus minimising the $T$-count
of a $T+\CNOT$ circuit is \mbox{NP-hard}. From a graph
on $n$ vertices we construct a tensor with $d=O(n^2)$ marker coordinates.
Its length is at least $4d$, with equality precisely when the graph is
$3$-colourable. At equality the marker slices span a space with a basis
of rank-two alternating matrices over an extension field. One such matrix determines
a $3$-colouring of the original graph.
\mbox{We also provide a Lean formalization.}
\end{abstract}
\maketitle
\vspace{-9pt}
\tableofcontents
\par\removelastskip
\clearpage

\section{Introduction}\label{sec:intro}

\subsection{The problem}
Let $v$ be a nonzero vector in $\F^N$. A move in the binary Tensor Game
adds the cube $v^{\otimes 3}$, whose $(i,j,k)$ entry is $v_i v_j v_k$,
to the current tensor. The aim is to reach zero in as few moves as possible.
Since we work in characteristic two, a play from $S$ to zero is precisely
a decomposition of $S$ into cubes. Write
\begin{equation}\label{eq:length}
 \T_N=\Span_{\F}\{v^{\otimes3}:0\ne v\in\F^N\},\qquad
 \ell(S)=\min\left\{L:S=\sum_{j=1}^{L}v_j^{\otimes3},\quad
                       0\ne v_j\in\F^N\right\}.
\end{equation}
The empty sum is allowed. The input to $\game$ consists of an explicit
binary tensor $S$ of order three and a nonnegative integer $k$ written in
binary. The question is whether $\ell(S)\le k$. A tensor outside $\T_N$
is a no-instance.

Beiersdorf et al.~\cite{bounds} study the largest possible value
$D(N)=\max_{S\in\T_N}\ell(S)$, and prove that
$D(N)\le 3N^2/8+11N/4$. Here we fix an individual tensor and ask for
its distance from zero. Even deciding whether this distance attains a
given, explicitly certified lower bound is hard.

\begin{result}\label{thm:A}
For variable $N$, $\game$ is NP-complete. NP-hardness holds on inputs
$S\in\T_N$ for which the construction supplies a lower bound
$\ell(S)\ge k$, with $k$ divisible by four.
\end{result}

\begin{result}\label{thm:B}
In the $T+\CNOT$ model with $\CNOT$, $T^2$ and $T^4$ free, deciding
whether the minimum $T$-count of a given circuit is at most $k$ is
NP-complete. Computing this minimum is NP-hard even when the input is
diagonal and every paid gate in the input acts on a parity of at most
three bits.
\end{result}

We consider exact synthesis on the given wires. All circuits used to
realise the minimum must belong to the same gate model. A parity of
three bits, for instance, can be computed on one of the three wires
with two CNOT gates, phased, and uncomputed.

\subsection{Related work}
The phase-polynomial description of $T$-count leads to a decoding
problem for punctured Reed--Muller codes \cite{amy}. Signature tensors
give a convenient set of syndrome coordinates \cite{heyfron,bounds}.
The single-cube move in \eqref{eq:length} is the move used by
AlphaTensor-Quantum \cite{ruiz} when the objective counts individual
$T$ gates. Tensor methods for other objectives, including Toffoli count,
are discussed in \cite{khor}.

Two restrictions distinguish this problem from earlier hardness results.
H{\aa}stad's tensor rank problem \cite{hastad} allows three independent
factors in each summand. In \eqref{eq:length} all three factors must
coincide, and must be binary. Van de Wetering and Amy \cite{wetering}
prove NP-hardness of $T$-count optimisation for general Clifford$+T$
circuits. The restriction to the Hadamard-free gate set above changes
both the input circuits and the permitted implementations. Our reduction uses only the gates of Theorem~\ref{thm:B}.

After obtaining the results presented here, we also learned about a very
recent paper by Ganz~\cite[Theorem~1.1]{ganz} exploring a similar question
over $\mathbb{C}$. Ganz reduces graph \mbox{$3$-colourability} to the
tensor border rank problem, which asks whether a tensor is a limit of
sums of at most $k$ rank-one tensors.

\subsection{Outline of the proof}
For a graph $G$ we construct a signature tensor $S_G$ with $d$ coordinates
called \emph{markers}. The other coordinates are called \emph{data
coordinates}. Entries with exactly one marker describe $d$ alternating
matrices. Each matrix has an entry belonging to it alone. We prove
\begin{equation}\label{eq:main}
 \ell(S_G)\ge 4d,\qquad
 \ell(S_G)=4d\quad\Longleftrightarrow\quad G\text{ is $3$-colourable}.
\end{equation}
The forward construction from a colouring uses affine planes of four
points. The data entries must be fixed before a colouring is known. Translating some of the planes accounts for these entries
without using additional cubes.

For the converse, the rows of a shortest decomposition give a totally
isotropic space of dimension $2d$ in a space of dimension $\ell(S_G)$. At equality,
two commuting operators on the marker space yield an alternating matrix
of rank two with a prescribed value on every graph edge. The operators
are constructed over an algebraically closed field. Section~\ref{sec:graph}
explains how nine vertices for each vertex of $G$ suffice to recover a
binary colouring from the resulting representation.

The Lean formalization of the reduction is available at
\begin{center}
  \url{https://github.com/gltronred/tensorgame-np-hardness}.
\end{center}

\section{Signature tensors and phase polynomials}\label{sec:sign}

\subsection{Coordinates}
For a nonempty $I\subseteq\{1,\ldots,N\}$ of size at most three, write
$s_I$ for the entry of a signature tensor at any triple of indices whose
set of distinct elements is $I$. The following description is
\cite[Proposition~3.1]{bounds}. We recall its proof to keep track of
the supports used in Theorem~\ref{thm:B}.

\begin{proposition}\label{prop:basis}
A binary tensor $S$ belongs to $\T_N$ if and only if it is symmetric
and $S_{iij}=S_{ijj}$ for all $i,j$. The cubes
$\mathbf 1_J^{\otimes3}$, with $1\le |J|\le3$, form a basis of $\T_N$.
In particular
\[
 \dim\T_N=N+\binom N2+\binom N3.
\]
\end{proposition}

\begin{proof}
For a cube the coordinate $s_I$ is $\prod_{i\in I}v_i$, since a binary
entry is unchanged by squaring. This proves necessity. Under the two
stated conditions the coordinates $s_I$ determine $S$. The matrix whose
$J$-th column is the coordinate vector of $\mathbf 1_J^{\otimes3}$ has
entry $[I\subseteq J]$ in row $I$. Ordering the sets by size gives a
triangular matrix with ones on the diagonal.
\end{proof}

\subsection{The circuit model}
Put $\omega=\exp(\pi i/4)$ and $T=\diag(1,\omega)$. On a computational
basis vector a circuit acts as
\[
 |x\rangle\longmapsto\omega^{p(x)}|Ax\rangle,\qquad
 p(x)=\sum_{0\ne y\in\F^N} c_y [y^t x]\pmod 8.
\]
Here $A$ is an invertible binary matrix, $c_y\in\mathbb Z/8\mathbb Z$,
and $[y^t x]$ denotes the integer zero or one obtained by evaluating the
parity. A CNOT adds one current wire label to another. A $T$ gate adds
one to the coefficient of the label on its wire. Free powers of $T$
add even coefficients. Define the signature
\[
 S=\sum_{y\ne0}(c_y\bmod 2)y^{\otimes3}.
\]

\begin{proposition}\label{prop:phase}
The minimum $T$-count of the circuit is $\ell(S)$. Every $S\in\T_N$
is the signature of a diagonal circuit, constructible in polynomial time,
whose paid gates phase parities of support at most three.
\end{proposition}

\begin{proof}
We include the phase argument of \cite{amy,heyfron,bounds}. For Boolean
variables, the expansion of $(1-\prod_{i:y_i=1}(1-2x_i))/2$ gives
\[
 [y^t x]\equiv \sum_i y_i x_i
   -2\sum_{i<j}y_i y_j x_i x_j
   +4\sum_{i<j<k} y_i y_j y_k x_i x_j x_k\pmod 8.
\]
The multilinear coefficients are uniquely determined modulo eight, as
one sees by evaluating on the indicator vectors of successive subsets.
Thus the linear coefficients modulo two, the quadratic coefficients
divided by $-2$ modulo two, and the cubic coefficients divided by four
modulo two determine the entries of $S$. Every implementation has the
same signature, and each paid gate contributes one cube.

Conversely, implement a shortest decomposition by computing each
parity, applying $T$ and undoing the parity computation. Its phase differs
from the desired one by even linear terms and multiples of $4x_i x_j$.
All these terms are free, since
$4x_i x_j=2x_i+2x_j-2[x_i\oplus x_j]$. Gaussian elimination implements
$A$ with CNOT gates. Finally, solving the triangular system of
Proposition~\ref{prop:basis} gives the asserted diagonal input circuit.
\end{proof}

\subsection{The size of the syndrome}
For $N\ge4$ put $\Phi(z)=\sum_{y\ne0}z_y y^{\otimes3}$. By
\cite[Proposition~8.1]{bounds} and \cite{amy},
\begin{equation}\label{eq:rm}
 \ker\Phi=\RM(N-4,N)^*,\qquad
 \ell(S)=\min_{\Phi(z)=S}\wt(z).
\end{equation}
Here the star deletes the zero evaluation point. Indeed, the product of
a monomial of degree at most $N-4$ with a nonconstant squarefree monomial
of degree at most three sums to zero over $\F^N$. The latter monomial
vanishes at zero, so puncturing preserves this orthogonality. Equality
of dimensions follows from Proposition~\ref{prop:basis} and injectivity
of puncturing in degree $N-4$, since the indicator of zero has degree $N$.
Repeated cubes cancel, proving the weight formula. In this formulation
our input consists of the $N+\binom N2+\binom N3$ syndrome bits.
A received word of length $2^N-1$ would give a different input-size
parameter.

\section{A graph construction in characteristic two}\label{sec:graph}

For a field $K$ of characteristic two, put
\[
 [u,v]=u_1v_2+u_2v_1\qquad (u,v\in K^2).
\]
A \emph{determinant representation} of a graph assigns a vector $z_i\in K^2$
to every vertex so that $[z_i,z_j]=1$ on every edge. The three nonzero
vectors of $\F^2$ have determinant one in distinct pairs. A proper
$3$-colouring thus gives such a representation over $\F$. The converse
over an extension field requires some care, since there are then more
than three nonzero vectors.

\noindent\textbf{The graph $H$.}
Let $G$ be a finite simple graph on $n$ vertices. Start with adjacent anchors
$A_0,A_1$. For every vertex $v$ of $G$ introduce nine vertices
$v_0,\ldots,v_8$. Within a copy we suppress $v$ and use the indices
$0,\ldots,8$ as names. The neighbours of $A_0$ in this copy are
$0,1,4,5$, and those of $A_1$ are $2,3,6,7$. The edges within the copy
are shown in Figure~\ref{fig:local}. For each edge $vw$ of $G$ add
$v_8w_8$. These are all the edges. In particular
\begin{equation}\label{eq:order}
 m=|V(H)|=9n+2,\qquad |E(H)|=20n+1+|E(G)|.
\end{equation}

\begin{figure}[ht]
\centering
\begin{minipage}[c]{.43\linewidth}
\centering
\begin{tikzpicture}[x=1.01cm,y=1.02cm,every node/.style={circle,draw,inner sep=1pt,minimum size=14pt,fill=white,font=\small}]
 \node (n0) at (-1.57,0) {0};
 \node (n1) at (-2.66,-.83) {1};
 \node (n2) at (-.48,-.83) {2};
 \node (n3) at (-1.57,-1.66) {3};
 \node (n4) at (2.66,-.83) {4};
 \node (n5) at (1.57,-1.66) {5};
 \node (n6) at (1.57,0) {6};
 \node (n7) at (.48,-.83) {7};
 \node[double,minimum size=13pt] (n8) at (0,.8) {8};
 \draw (n0)--(n1)--(n3)--(n2)--(n0);
 \draw (n6)--(n4)--(n5)--(n7)--(n6);
 \draw (n0)--(n6)--(n8)--(n0) (n3)--(n5);
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.55\linewidth}
\centering
\small
\setlength{\tabcolsep}{4.7pt}
\begin{tabular}{c@{\quad}*{9}{c}}
 \toprule
 $f(v)$ & $0$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$\\
 \midrule
 $0$ & 1&2&2&0&1&2&2&0&0\\
 $1$ & 2&1&0&2&2&1&0&2&1\\
 $2$ & 1&2&2&0&2&1&0&2&2\\
 \bottomrule
\end{tabular}
\end{minipage}
\caption{The twelve edges inside a copy, with the anchors omitted.
The last column of the table gives back the input colour $f(v)$.
Only vertex $8$ is joined to other copies.}\label{fig:local}
\end{figure}

\begin{lemma}\label{lem:graph}
A proper $3$-colouring of $G$ extends to a proper $3$-colouring of $H$
with $v_8$ coloured as $v$. Conversely, a determinant representation of
$H$ over any field of characteristic two gives a proper $3$-colouring of $G$.
\end{lemma}
\begin{proof}
Give $A_0,A_1$ colours $0,1$, respectively. In each copy use the row
in Figure~\ref{fig:local} indexed by the colour of the original vertex.
Each row gives distinct colours at the endpoints of all twelve
internal edges and all eight edges to the anchors.
The last column checks the remaining edges.

For the converse, the anchor vectors form a basis of determinant one.
A single change of basis in $\mathrm{SL}_2(K)$ sends them to $(1,0)$
and $(0,1)$. The anchor edges in the first quadrilateral now give
\[
 z_0=(x,1),\qquad z_1=(x',1),\qquad z_2=(1,y),\qquad z_3=(1,y').
\]
The edges $01,23,02,13$ give
\[
 x+x'=y+y'=1,\qquad xy=x'y'=0.
\]
Consequently $1+x+y=0$ and $x(x+1)=0$. Thus all four parameters
lie in $\F$. The same argument for the other quadrilateral gives
$z_6=(1,z)$ with $z\in\F$. Edge $06$ implies $xz=0$.

Write $z_8=(p,q)$. Edges $08,68$ imply $p+xq=q+zp=1$.
Substitution using $xz=0$ gives
\begin{equation}\label{eq:port}
 z_8=(1+x,1+z)\in\{(1,0),(0,1),(1,1)\}.
\end{equation}
The same basis was used in every copy. Since $[z_{v_8},z_{w_8}]=1$
whenever $vw$ is an edge, these three vectors colour $G$.
\end{proof}

\section{The tensor associated with a graph}\label{sec:tensor}

\subsection{Alternating slices}
For column vectors $r,s$ indexed by a finite set $\data$, put
$r\tw s=rs^t+sr^t$. In characteristic two an alternating matrix is
symmetric with zero diagonal. In particular $r\tw s$ is alternating.
Its $(i,j)$ entry is the determinant of $(r_i,s_i)$ and $(r_j,s_j)$.

Adjoin four new data coordinates to $V(H)$. Denote their unit vectors
by $a_0,a_1,b_0,b_1$, and use the same letters for the coordinates when
no ambiguity is possible. Thus $|\data|=m+4$. Let $B$ be the adjacency
matrix of $H$, extended by zero on the four new coordinates. Let
$\holes$ consist of two types of unordered pairs, called \emph{holes}.
\begin{itemize}
\item Each pair of distinct nonadjacent vertices of $H$ is a hole.
\item Each pair formed by a vertex of $H$ and a new coordinate is a hole.
\end{itemize}
For a hole $p=\{r,s\}$ write $E_p=e_r\tw e_s$, where $e_r,e_s$
are unit vectors. The set of markers is the disjoint union
$\tagset=\{0,1\}^2\sqcup\holes$. For each marker we prescribe a slice
\begin{equation}\label{eq:slices}
 Q_{ij}=B+a_i\tw b_j\quad(i,j\in\{0,1\}),\qquad
 Q_p=E_p\quad(p\in\holes).
\end{equation}
The four markers indexed by $(i,j)$ are called \emph{distinguished}.

\begin{definition}\label{def:private}
An entry $(r,s)$ is \emph{private} to the slice $Q_\mu$ if its value is
one in $Q_\mu$ and zero in all the other slices.
\end{definition}

Every slice in \eqref{eq:slices} has a private entry. Use $(a_i,b_j)$
for a distinguished marker and the endpoints of $p$ for a hole marker.
The slices are therefore linearly independent over every extension of
$\F$. The disjoint supports at the private entries will also detect the
coefficients of linear combinations.

\subsection{The remaining entries}
For binary data vectors $t,r,s$ define
\begin{equation}\label{eq:plane}
 \CC(t;r,s)=\sum_{\alpha,\beta\in\F}
                  (t+\alpha r+\beta s)^{\otimes3}.
\end{equation}
The coordinates of $S_G$ are indexed by $\tagset\sqcup\data$. Specify
the entries symmetrically as follows.
\begin{enumerate}
\item With at least two marker positions, the entry is zero. A repeated
marker occupies two positions.
\item With one marker $\mu$ and two data positions $r,s$, the entry is
$(Q_\mu)_{rs}$.
\item On the data coordinates alone the tensor is
\begin{equation}\label{eq:targetdata}
 R_0=\sum_{i,j\in\{0,1\}}\CC(0;a_i,b_j)
       +\sum_{p=\{r,s\}\in\holes}\CC(0;e_r,e_s).
\end{equation}
\end{enumerate}
The tensor $S_G$ belongs to $\T_N$ by Proposition~\ref{prop:basis}.
Indeed, \eqref{eq:targetdata} is a sum of cubes. The repeated-index
condition across a marker and a data coordinate reads $0=(Q_\mu)_{rr}$.
For two markers both entries vanish. The parameters are
\begin{equation}\label{eq:params}
 d=|\tagset|=4+\binom m2-|E(H)|+4m,\qquad
 N=d+m+4,\qquad k=4d .
\end{equation}
In particular all entries and the budget are specified by $G$ alone.

\section{From a colouring to a decomposition}\label{sec:yes}

Let $\eta\in\F^{\tagset}$ be nonzero. Use the four columns
\begin{equation}\label{eq:block}
        (\eta,t+\alpha r+\beta s),\qquad \alpha,\beta\in\F .
\end{equation}
Their data vectors sum to zero. The sum of their outer squares is
$r\tw s$, since only the terms containing $\alpha\beta$ survive.
It follows that the four cubes vanish on entries with at least two
marker positions, contribute $\eta_\mu(r\tw s)$ to slice $\mu$,
and contribute $\CC(t;r,s)$ on the data coordinates. In particular
the translation $t$ affects only the last contribution.

For an alternating matrix $L$ and a data vector $t$, set
\[
 \Delta(L,t)_{ijk}=L_{ij}t_k+L_{jk}t_i+L_{ki}t_j .
\]
Expanding the cubes and summing first over $\alpha,\beta$ gives
\begin{equation}\label{eq:translate}
 \CC(t;r,s)+\CC(0;r,s)=\Delta(r\tw s,t).
\end{equation}
Indeed, terms with two copies of $t$ vanish by the first moment,
and those with one copy give the second moment in each pair of
positions. The six terms in $\Delta(r\tw s,t)$ are symmetric in
$r,s,t$, even when some of the indices coincide.

\begin{proposition}\label{prop:yes}
If $G$ is $3$-colourable, then $S_G$ is a sum of $4d$ nonzero binary cubes.
\end{proposition}
\begin{proof}
Colour $H$ using Lemma~\ref{lem:graph}. Encode the colours $0,1,2$
by $(1,0),(0,1),(1,1)$ and let $u,v$ be the two coordinate functions,
extended by zero at the four new coordinates. Thus $u\tw v$ agrees
with $B$ on the edges of $H$. For $i,j\in\{0,1\}$ set
\[
 L_{ij}=(u+a_i)\tw(v+b_j).
\]
The matrix $Q_{ij}+L_{ij}$ vanishes on the edges and on all pairs
among the four new coordinates. Hence there are unique bits
$\lambda_{ij,p}$ such that
\begin{equation}\label{eq:lambda}
 Q_{ij}=L_{ij}+\sum_{p\in\holes}\lambda_{ij,p}E_p.
\end{equation}
Let $\varepsilon_\mu$ denote the unit vector of marker $\mu$.
Use one block \eqref{eq:block} for each marker, with parameters
\[
\begin{array}{c|ccc}
 \text{marker} & \eta & \text{directions} & \text{translation}\\ \hline
 (i,j)&\varepsilon_{ij}& u+a_i,\ v+b_j & 0\\[2pt]
 p=\{r,s\} & \displaystyle\varepsilon_p+
          \sum_{i,j}\lambda_{ij,p}\varepsilon_{ij} & e_r,\ e_s & t_p .
\end{array}
\]
Every marker vector is nonzero. Equation~\eqref{eq:lambda} gives the
distinguished slices, and the coefficient of $\varepsilon_p$ gives
exactly $Q_p$. It remains to choose $t_p$ so that the data tensor is
\eqref{eq:targetdata}.

Put $h=u+v$, $a=a_0+a_1$ and $b=b_0+b_1$. In the four distinguished
blocks the cube of each $u+a_i$ and each $v+b_j$ occurs twice. Thus
\begin{align*}
 \sum_{i,j}\CC(0;u+a_i,v+b_j)
 &=\sum_{i,j}(h+a_i+b_j)^{\otimes3}\\
 &=\CC(h+a_0+b_0;a,b).
\end{align*}
The target sum is given by the same expression with $h=0$.
By \eqref{eq:translate} the discrepancy is exactly
\[
   \Delta(a\tw b,h)=\Delta(h\tw a,b).
\]
Now $h\tw a$ is supported on holes, because $h$ is supported on the
vertices and $a$ on new coordinates. For $p=\{r,s\}$ choose
\begin{equation}\label{eq:correction}
                   t_p=(h\tw a)_{rs}\,b.
\end{equation}
The change in the other blocks is
$\sum_p\Delta(E_p,t_p)=\Delta(h\tw a,b)$, which cancels the
discrepancy. This gives exactly $d$ blocks of four legal columns.
\end{proof}

\section{A lower bound from the marker slices}\label{sec:bound}

The converse needs only the entries involving a marker. We first state
the algebraic result independently of the graph. For an alternating
matrix $Q$ write $Q(x,y)=x^t Qy$.

\begin{theorem}\label{thm:extraction}
Let $\tagset$ and $\data$ be disjoint coordinate sets, with
$|\tagset|=d>0$. Suppose a binary signature tensor is zero on entries with at
least two marker positions and has alternating one-marker slices
$Q_\mu$ on $\data$. Suppose each slice has a private entry.
If the tensor is a sum of $L$ binary cubes, then $L\ge4d$.
If $L=4d$, the span of the $Q_\mu$ over a field extension $K$ of
$\F$ has a basis consisting of matrices of rank two.

In particular, for each nonempty $I\subseteq\tagset$ there exist
$c_\mu\in K$ and $r,s\in K^\data$ such that
\begin{equation}\label{eq:extract}
       \sum_{\mu\in I}c_\mu\ne0,\qquad
       \sum_{\mu\in\tagset}c_\mu Q_\mu=r\tw s.
\end{equation}
\end{theorem}

\subsection{Rows of a decomposition}
Arrange the $L$ columns in a matrix. Write $w_\mu\in\F^L$ for the
marker rows and $b_i\in\F^L$ for the data rows. We regard these rows
as vectors over any characteristic-two extension field $K$.
Use the ordinary bilinear dot product on $K^L$ and write $\circ$ for
coordinatewise multiplication. Define
\[
  Wv=\sum_{\mu\in\tagset}v_\mu w_\mu,\qquad
  Xx=\sum_{i\in\data}x_i b_i,\qquad
  A_xv=(Wv)\circ(Xx).
\]
Thus $W,A_x$ map $K^{\tagset}$ to $K^L$, and $x\in K^\data$.
The map $(x,v)\mapsto A_xv$ is bilinear.

\begin{lemma}\label{lem:identities}
For every $u,v\in K^{\tagset}$ and $x,y\in K^\data$ one has
\begin{align}
 \dotp{Wu}{Wv}
  =\dotp{Wu}{A_xv}
  =\dotp{A_xu}{A_xv}&=0,\label{eq:iso}\\
 \dotp{A_xu}{A_yv}&=\dotp{A_xv}{A_yu},\label{eq:symm}\\
 F_v(x,y):=\dotp{A_xv}{A_yv}
      &=\sum_{\mu\in\tagset} v_\mu^2 Q_\mu(x,y).
      \label{eq:fv}
\end{align}
The map $W$ is injective and $F_v$ is a nonzero alternating form for
each $v\ne0$.
\end{lemma}

\begin{proof}
For the first equality with zero in \eqref{eq:iso}, repeat a marker index and use
$w_\mu\circ w_\mu=w_\mu$. For the second, expand the two marker rows
and the data row. For the third, writing $x^{[2]}$ for the vector of
squared entries, we have
$(Xx)\circ(Xx)=X(x^{[2]})$ because the $b_i$ are binary.
It follows that $\dotp{A_xu}{A_xv}=\dotp{Wu}{A_{x^{[2]}}v}$.
Commutativity of coordinatewise multiplication gives
\eqref{eq:symm}. Using $(Wv)\circ(Wv)=W(v^{[2]})$ in the same way
gives \eqref{eq:fv}. At the private entry of $Q_\mu$ the matrix of
$F_v$ has value $v_\mu^2$. In particular $F_v=0$ implies $v=0$,
and $Wv=0$ implies $F_v=0$.
\end{proof}

\subsection{The generic vector}
For $s\in K^\data$ put
\[
       U_s=\{v\in K^{\tagset}: A_s v\in\im W\}.
\]
This is the kernel of $A_s$ modulo $\im W$. If $U_s=0$ then
$\im W+\im A_s$ is a direct sum of dimension $2d$. By
\eqref{eq:iso} it is totally isotropic. The dot product is nondegenerate,
so the dimension of a totally isotropic space cannot exceed $L/2$.
This proves the desired bound as soon as such an $s$ is found.
Related isotropic subspaces occur in lower bounds for layers of
controlled-controlled-$Z$ gates \cite{mazumder}. Here we will need
the structure of the equality case.

Take three vectors $a,b,c$ whose $3|\data|$ coordinates are algebraically
independent indeterminates over $\F$. For the remainder of the proof put
\[
     K_0=\F(a_i,b_i,c_i:i\in\data),\qquad K=\overline{K_0}.
\]
The letters $a,b,c$ in Sections~\ref{sec:bound}--\ref{sec:equality}
denote generic vectors, independently of the four added coordinates
of Section~\ref{sec:tensor}.

\begin{lemma}\label{lem:generic}
The following assertions hold over $K$.
\begin{enumerate}
\item $U_a=0$ and $U_{b+\lambda a}=0$ for every $\lambda\in K$.
\item If $0\ne v\in U_{c+\lambda a+\mu b}$ for some $\lambda,\mu\in K$,
then $\rk F_v=2$ and $F_v(a,b)\ne0$.
\end{enumerate}
\end{lemma}

The first assertion at $a$ gives $L\ge4d$. The assertion about the
line ensures that a certain pairing is nonsingular. The assertion about
the plane will allow us to split this pairing into orthogonal lines.

\section{A line and a plane of generic vectors}\label{sec:generic}

\subsection{Derivations over the parameter field}
We give a proof of Lemma~\ref{lem:generic} which also works when
the parameters are inseparable over $K_0$. For an intermediate field
$E$, a derivation $D:E\to K$ is an additive map with
$D(xy)=xD(y)+yD(x)$. In characteristic two $D(x^2)=0$.
On $K_0$ one can prescribe $Da,Db,Dc$ arbitrarily by formal
differentiation of rational functions.

\begin{lemma}\label{lem:derive}
Let $E=K_0(\theta_1,\ldots,\theta_r)\subseteq K$. The triples
$(Da,Db,Dc)$ arising from derivations $D:E\to K$ with
$D\theta_j=0$ for every $j$ form a $K$-linear subspace of
$(K^\data)^3$ of codimension at most $r$.
\end{lemma}

\begin{proof}
Adjoin the $\theta_j$ in order. Suppose a derivation is defined on
the preceding field $E'$ and that $q(T)=\sum_i q_i T^i$ is the
minimal polynomial of the next element $\theta$ over $E'$.
The prescription $D\theta=0$ is possible precisely when
\begin{equation}\label{eq:obstruction}
                         \sum_i D(q_i)\theta^i=0 .
\end{equation}
Indeed, differentiate coefficients in $E'[T]$ and evaluate at $\theta$.
The product rule shows that the resulting map annihilates the entire
ideal $(q)$ if it annihilates $q$. It then descends to the field
$E'[T]/(q)$. The extension, when it exists, is unique for this
prescribed value of $D\theta$. Thus \eqref{eq:obstruction} imposes
at most one linear condition on the preceding space of triples.
Iterating proves the claim without dividing by $q'(\theta)$.
\end{proof}

\subsection{The constraint on variations}
Use the three choices of $s$ and $E$ in the following table. In each
row $r$ is the number of parameters adjoined and $\pi$ gives $Ds$ for
a triple $(\alpha,\beta,\gamma)=(Da,Db,Dc)$ when the derivatives of
the parameters vanish.
\[
\begin{array}{ccll}
 \toprule
 r & s & E & \pi(\alpha,\beta,\gamma)\\ \midrule
 0 & a & K_0 & \alpha\\
 1 & b+\lambda a & K_0(\lambda) & \beta+\lambda\alpha\\
 2 & c+\lambda a+\mu b & K_0(\lambda,\mu)&
                          \gamma+\lambda\alpha+\mu\beta\\
 \bottomrule
\end{array}
\]
Each $\pi$ is surjective. Let $\mathcal D$ be the space of triples in
Lemma~\ref{lem:derive} for the corresponding row.

Suppose $U_s\ne0$. The homogeneous linear system
\begin{equation}\label{eq:bad}
                         A_s v=Wq
\end{equation}
has coefficients in $E$. Its solution space over $K$ is obtained by
extending scalars from $E$, as follows by row reduction. Since $W$ is
injective, a nonzero solution has $v\ne0$. Choose such a solution
$v,q$ over $E$. Applying an admissible derivation entry by entry gives
\[
                  A_{Ds}v+A_s(Dv)=W(Dq).
\]
Pair this equation with $A_yv$ for an arbitrary $y\in K^\data$.
The right hand side vanishes by \eqref{eq:iso}. The second summand
on the left vanishes as well, since
\[
 \dotp{A_s(Dv)}{A_yv}
 =\dotp{A_sv}{A_y(Dv)}=\dotp{Wq}{A_y(Dv)}=0 .
\]
Consequently
\begin{equation}\label{eq:tangent}
   \mathcal D\subseteq \pi^{-1}(\rad F_v),\qquad
   \rk F_v=\codim \pi^{-1}(\rad F_v)\le r .
\end{equation}
A nonzero alternating form has rank at least two, as witnessed by
any nonzero off-diagonal entry and the corresponding two-by-two
principal submatrix. In the first two rows we must therefore have $U_s=0$. This proves the first part of Lemma~\ref{lem:generic}.

\subsection{Equality on the plane}
In the last row of the table, both subspaces in \eqref{eq:tangent}
have codimension two. Thus $\rk F_v=2$ and
\begin{equation}\label{eq:allvariations}
  (\alpha,\beta,\lambda\alpha+\mu\beta)\in \mathcal D
                   \qquad\text{for all }\alpha,\beta\in K^\data .
\end{equation}
In particular one can prescribe $Da,Db$ independently while keeping
$Ds=0$. If $F_v(a,b)=0$, differentiate this equality. The coefficients
of $F_v$ have derivative zero by \eqref{eq:fv}. Hence
\[
                F_v(\alpha,b)+F_v(a,\beta)=0
                \qquad\text{for all }\alpha,\beta.
\]
It follows that $F_v(a,e_i)=0$ for every data unit vector $e_i$.
Differentiate these identities once more, using \eqref{eq:allvariations}
with arbitrary $\alpha$. We obtain $F_v(\alpha,e_i)=0$ for all
$\alpha,i$, contrary to $v\ne0$.

We have so far taken the solution over $E$. For any other nonzero
solution $v',q'$ over $E$, equality in \eqref{eq:tangent} gives
$\rad F_{v'}=\pi(\mathcal D)=\rad F_v$. Both forms descend to the
same two-dimensional quotient. Alternating forms on this quotient
form a one-dimensional space, so $F_{v'}=\rho F_v$ for some
$\rho\in K^\times$. Reading private entries gives
$(v'_\nu)^2=\rho v_\nu^2$ for every marker $\nu$. Choose an index with
$v_\nu\ne0$. The ratio $v'_\nu/v_\nu$ has square $\rho$, and squaring
is injective in a field. Thus $v'$ is a scalar multiple of $v$.
Extending scalars in \eqref{eq:bad} now shows that $U_s=Kv$. The
rank and nonvanishing conclusions hold for every nonzero vector of
this line. This completes the proof of Lemma~\ref{lem:generic}.

\section{Equality in the lower bound}\label{sec:equality}

We finish the proof of Theorem~\ref{thm:extraction}. Suppose henceforth
that $L=4d$. Write $V=K^{\tagset}$ and $W_0=\im W$. The calculation
in Section~\ref{sec:bound} and Lemma~\ref{lem:generic} give
\begin{equation}\label{eq:selfdual}
      Y=W_0\oplus\im A_a,\qquad
      \dim Y=2d,\qquad Y=Y^\perp .
\end{equation}

\subsection{The pairing}
Define a symmetric bilinear form on $V$ by
\[
                    R(u,v)=\dotp{A_a u}{A_b v}.
\]
Symmetry follows from \eqref{eq:symm}.

\begin{lemma}\label{lem:pair}
The form $R$ is nondegenerate.
\end{lemma}
\begin{proof}
Let $U=\rad R$. If $v\in U$ then $A_bv$ is orthogonal to $\im A_a$
by definition and to $W_0$ by \eqref{eq:iso}. By \eqref{eq:selfdual}
there are unique vectors $q(v),Tv$ in $V$ such that
\[
                   A_bv=Wq(v)+A_aTv .
\]
They depend linearly on $v$. For each $u\in V$ we have
\[
 R(Tv,u)=\dotp{A_bv-Wq(v)}{A_bu}=0 .
\]
Thus $T$ maps $U$ into $U$. If $U\ne0$, algebraic closedness gives
$0\ne v\in U$ with $Tv=\lambda v$. Then
$A_{b+\lambda a}v=Wq(v)$, contrary to Lemma~\ref{lem:generic}.
\end{proof}

\subsection{Two commuting operators}
The quotient $W_0^\perp/W_0$ has dimension $2d$.
The maps induced there by $A_a$ and $A_b$ give a direct sum
decomposition into two copies of $V$. Indeed, if
$A_a u+A_b v\in W_0$, pairing with the images of $A_a$ and $A_b$
gives $v=0$ and $u=0$ by Lemma~\ref{lem:pair}. Since $A_c V$
lies in $W_0^\perp$, unique endomorphisms $P,Q$ of $V$ satisfy
\begin{equation}\label{eq:pq}
            A_c v\equiv A_a Pv+A_b Qv\pmod{W_0}.
\end{equation}
Pairing \eqref{eq:pq} with $A_bu$ and $A_au$, respectively, gives
\[
 R(Pv,u)=\dotp{A_cv}{A_bu},\qquad
 R(Qv,u)=\dotp{A_cv}{A_au}.
\]
Both right hand sides are symmetric in $u,v$. Thus $P$ and $Q$ are
self-adjoint for $R$. Substituting \eqref{eq:pq} twice gives
\[
 0=\dotp{A_cv}{A_cu}
   =R(Pv,Qu)+R(Qv,Pu)=R(v,(PQ+QP)u).
\]
Nondegeneracy and characteristic two imply $PQ=QP$.

\subsection{An orthogonal eigenbasis}
If $v$ is a common eigenvector with eigenvalues $\lambda,\mu$, then
\eqref{eq:pq} puts $v$ in $U_{c+\lambda a+\mu b}$. Consequently
\begin{equation}\label{eq:good}
                   \rk F_v=2,\qquad R(v,v)=F_v(a,b)\ne0 .
\end{equation}
Commuting endomorphisms over $K$ have a common eigenvector in every
nonzero common invariant subspace. To see this, take a nonzero
eigenspace of the first operator restricted to that subspace and use
invariance under the second operator. By \eqref{eq:good} the resulting
line splits off orthogonally. Its orthogonal complement is invariant
under both operators by self-adjointness. Induction gives an
$R$-orthogonal basis $v_1,\ldots,v_d$ of common eigenvectors.

The matrix with columns $v_j^{[2]}$ has determinant equal to the square
of the determinant of the matrix with columns $v_j$. It is therefore
invertible. Equations~\eqref{eq:fv} and \eqref{eq:good} show that
$F_{v_1},\ldots,F_{v_d}$ are a basis of the slice space consisting of
rank-two alternating forms. If $I\ne\varnothing$, the linear functional
$(c_\mu)\mapsto\sum_{\mu\in I}c_\mu$ cannot vanish on all the columns
$v_j^{[2]}$. Choose one on which it is nonzero.

Finally, every rank-two alternating matrix $F$ is a wedge. For example,
choose $p,q$ with $F_{pq}\ne0$. Columns $p$ and $q$ form a basis of
the column space, and reading rows $p,q$ gives
\[
       F_{ij}=\frac{F_{ip}F_{jq}+F_{iq}F_{jp}}{F_{pq}} .
\]
This yields \eqref{eq:extract} and completes the proof of
Theorem~\ref{thm:extraction}.\hfill$\square$

\section{Recovering the colouring}\label{sec:no}

\begin{proposition}\label{prop:no}
For the tensor of Section~\ref{sec:tensor}, every decomposition has at
least $4d$ columns. A decomposition with $4d$ columns implies that $G$
is $3$-colourable.
\end{proposition}
\begin{proof}
The lower bound follows from the private entries in \eqref{eq:slices}
and Theorem~\ref{thm:extraction}. At equality use \eqref{eq:extract} with
$I=\{0,1\}^2$, the four distinguished markers. Write
\[
   r\tw s=\sum_{i,j}c_{ij}Q_{ij}+\sum_{p\in\holes}c_pE_p,\qquad
   \sigma=\sum_{i,j} c_{ij}\ne0 .
\]
At an edge $xy$ of $H$, all four distinguished slices have entry one
and every hole slice has entry zero. Hence
$r_xs_y+r_ys_x=\sigma$ on every edge. The vectors
\[
                         z_x=(\sigma^{-1}r_x,s_x),
                         \qquad x\in V(H),
\]
give a determinant representation of $H$ over $K$. Lemma~\ref{lem:graph}
then gives a proper $3$-colouring of $G$.
\end{proof}

Propositions~\ref{prop:yes} and \ref{prop:no} prove \eqref{eq:main}.
The use of a specified set $I$ in \eqref{eq:extract} is essential to
this argument. Each hole slice is already a rank-two matrix, but its
restriction to the edges of $H$ vanishes identically.

\section{Proof of the complexity results}\label{sec:complexity}

Give $V(H)$ its natural order, with the two anchors first and the
nine vertices of each copy consecutive. Put the four added data
coordinates last. Each hole can then be indexed by a pair $(r,s)$
with $r$ a vertex and $s$ a later data coordinate. Scan all $m(m+4)$
candidate pairs, retaining exactly the holes. From \eqref{eq:params},
\begin{equation}\label{eq:bounds}
   d\le4+m(m+4),\qquad N\le m+8+m(m+4),\qquad k=4d .
\end{equation}
There is no need to sum \eqref{eq:targetdata} anew for each triple.
For distinct $r,s$, the tensor $\CC(0;e_r,e_s)$ is one precisely on
the triples whose set of distinct indices is $\{r,s\}$. Indeed,
$e_r^{\otimes3}+e_s^{\otimes3}$ removes the two constant triples from
$(e_r+e_s)^{\otimes3}$. Thus the data entry is one precisely when
the set of indices is a hole or a pair $\{a_i,b_j\}$.

With candidate labels fixed, the only tests that query the original
graph are adjacencies between two vertices labelled $8$ in different
copies. With a Boolean input matrix $G$ of zero diagonal, we may read
an undirected edge as $G_{ij}\lor G_{ji}$. Each candidate test or
entry of the tensor is a constant, such an edge bit or its complement.
There are at most
\begin{equation}\label{eq:probes}
                 m(m+4)+\bigl(m+8+m(m+4)\bigr)^3
\end{equation}
positions to inspect, even allowing all candidate labels in the scan.
Producing the list of active labels and the dense tensor therefore
takes polynomial time. The counters and labels have $O(\log(n+2))$
bits, and the scan has $O((n+1)^6)$ positions.

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Graph $3$-colourability is NP-complete \cite{garey}. Apply the
polynomial-time map $G\mapsto (S_G,4d)$ and use \eqref{eq:main}.
For membership in NP, the cubes in a shortest decomposition are
linearly independent over $\F$. A dependence would give a nonempty
subcollection with sum zero, which could be deleted. By
Proposition~\ref{prop:basis} at most $N+\binom N2+\binom N3$ columns
are needed, even if the binary threshold is very large. A verifier
checks the length, nonzero condition and every entry of the cube sum
by parity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Use Proposition~\ref{prop:phase} to construct, from $S_G$, a diagonal
circuit of polynomial size and signature $S_G$. Its minimum $T$-count
is $\ell(S_G)$, so comparison with $4d$ decides $3$-colourability.
Conversely, for any input circuit, track the current wire parities
through the CNOT gates and add the corresponding cube at each paid
gate. This computes the signature in polynomial time, and the preceding
verifier then applies. The argument also covers an encoding with
unused wires, since projecting away unused coordinates cannot increase
a decomposition length and zero padding gives the reverse inequality.
\end{proof}

\begin{corollary}\label{cor:rm}
For the punctured codes $\RM(N-4,N)^*$ with $N\ge4$, deciding whether
the coset specified by its degree-one, degree-two and degree-three
moments contains a word of weight at most $k$ is NP-complete.
\end{corollary}
\begin{proof}
The moment coordinates give the tensor in Proposition~\ref{prop:basis}.
Apply \eqref{eq:rm} and Theorem~\ref{thm:A}. The reduction always gives
$N\ge4$.
\end{proof}

The input convention in this corollary matters. The reduction outputs
a syndrome of size polynomial in $N$. A full received word would have $2^N-1$ bits, exponential in $N$. Likewise \eqref{eq:main} distinguishes equality
from strict inequality and gives no fixed multiplicative approximation
gap.

\section{Examples and verification}\label{sec:verify}

\subsection{Two graphs with the same parameters}
Consider the complete bipartite graph $K_{2,3}$ and the disjoint
union $K_4\sqcup K_1$. Both have five vertices and six edges.
The two derived graphs $H$ have $47$ vertices and $107$ edges, so
both tensors have $1166$ markers and $1217$ coordinates.
The first input admits two colours. The second contains a clique of size
four. Therefore
\[
 \ell(S_{K_{2,3}})=4664,\qquad
 \ell(S_{K_4\sqcup K_1})>4664.
\]
In particular the number of markers and the size of the tensor alone
do not determine whether equality holds.

\begin{table}[ht]
\centering
\caption{Parameters of the reduction. An equality in the last column
is witnessed by the four-column construction. Strict inequalities
follow from Proposition~\ref{prop:no}.}\label{tab:examples}
\smallskip
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
 $G$ & $|V(G)|$ & $|E(G)|$ & $m$ & $d$ & $N$ & $\ell(S_G)$\\
\midrule
 $K_1$ & 1 & 0 & 11 & 82 & 97 & $=328$\\
 $K_2$ & 2 & 1 & 20 & 232 & 256 & $=928$\\
 $K_3$ & 3 & 3 & 29 & 462 & 495 & $=1848$\\
 $K_4$ & 4 & 6 & 38 & 772 & 814 & $>3088$\\
 $K_{2,3}$ & 5 & 6 & 47 & 1166 & 1217 & $=4664$\\
 $K_4\sqcup K_1$ & 5 & 6 & 47 & 1166 & 1217 & $>4664$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Direct checks}
The accompanying program \Lean{check\_construction.py} enumerates
all $76$ labelled simple graphs on zero through four vertices and
finds a colouring by exhaustive search whenever one exists. In each
of the $75$ colourable cases it constructs $4d$ nonzero columns and
computes their sum in the subset coordinates of
Proposition~\ref{prop:basis}. It compares the entire set of nonzero
coordinates against the target specified by \eqref{eq:slices} and
\eqref{eq:targetdata}. All comparisons passed. The program also checks
the two five-vertex examples above. For a noncolourable input the
program checks the graph and the parameters only. The exclusion of
short decompositions is a consequence of the proof.

\subsection{The Lean certificate}
We checked the certificate \Lean{TensorGame.lean} with
Lean~4.36.0 and Mathlib~v4.36.0. Its main theorem,
\Lean{TG.Stream.reduction}, takes a Boolean adjacency matrix with
zero diagonal. In the notation of this paper it verifies signature
validity, the equivalence
\[
       G\text{ is $3$-colourable}
       \quad\Longleftrightarrow\quad
       \ell(S_G)\le 4d,
\]
and bounds on the dimension, threshold and number of probes of the
output rule. The formal proof uses \Lean{TG.Frame.extract} for the
conclusion \eqref{eq:extract} needed in Section~\ref{sec:no}.
The argument in Section~\ref{sec:equality} also gives a basis of the
whole slice space. The formal reduction requires only one such linear combination.

The compiled module passed kernel replay with \Lean{leanchecker}.
The axiom report for \Lean{TG.Stream.reduction} lists
\Lean{propext}, \Lean{Classical.choice} and \Lean{Quot.sound}.
The complexity of graph $3$-colourability, the interpretation of the
bounded scans as a polynomial-time computation, membership in NP and
the passage to circuits are mathematical arguments outside that
Lean statement.

\section*{Statement on the use of AI}
OpenAI Codex assisted with the mathematical arguments, the Lean
formalization, the finite checks and the preparation of this manuscript.
Section~\ref{sec:verify} specifies the scope of the formal and
computational checks.

\end{document}